%% file: main.tex
\documentclass[11pt,reqno]{amsart}

\usepackage[margin=0.90in,footskip=24pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,multirow,tabularx,longtable}
\usepackage{graphicx}
\usepackage[table]{xcolor}
\usepackage{enumitem}
\usepackage{verbatim,fancyvrb}
\usepackage{microtype}
\AddToHook{env/verbatim/begin}{\microtypesetup{protrusion=false}}
\AddToHook{env/Verbatim/begin}{\microtypesetup{protrusion=false}}
\usepackage{placeins}
\usepackage{flafter}
\usepackage{float}
\newfloat{paperbox}{htbp}{lob}
\usepackage{needspace}
\usepackage{etoolbox}
\usepackage{newunicodechar}
\newunicodechar{₀}{\ifmmode_0\else\textsubscript{0}\fi}
\newunicodechar{₁}{\ifmmode_1\else\textsubscript{1}\fi}
\newunicodechar{₂}{\ifmmode_2\else\textsubscript{2}\fi}
\newunicodechar{₃}{\ifmmode_3\else\textsubscript{3}\fi}
\newunicodechar{₄}{\ifmmode_4\else\textsubscript{4}\fi}
\newunicodechar{₅}{\ifmmode_5\else\textsubscript{5}\fi}
\newunicodechar{₆}{\ifmmode_6\else\textsubscript{6}\fi}
\newunicodechar{₇}{\ifmmode_7\else\textsubscript{7}\fi}
\newunicodechar{₈}{\ifmmode_8\else\textsubscript{8}\fi}
\newunicodechar{₉}{\ifmmode_9\else\textsubscript{9}\fi}
\newunicodechar{⁰}{\ifmmode^0\else\textsuperscript{0}\fi}
\newunicodechar{⁴}{\ifmmode^4\else\textsuperscript{4}\fi}
\newunicodechar{⁵}{\ifmmode^5\else\textsuperscript{5}\fi}
\newunicodechar{⁶}{\ifmmode^6\else\textsuperscript{6}\fi}
\newunicodechar{⁷}{\ifmmode^7\else\textsuperscript{7}\fi}
\newunicodechar{⁸}{\ifmmode^8\else\textsuperscript{8}\fi}
\newunicodechar{⁹}{\ifmmode^9\else\textsuperscript{9}\fi}
\newunicodechar{ᵃ}{\ifmmode^a\else\textsuperscript{a}\fi}
\newunicodechar{ᵇ}{\ifmmode^b\else\textsuperscript{b}\fi}
\newunicodechar{ᶜ}{\ifmmode^c\else\textsuperscript{c}\fi}
\newunicodechar{ᵈ}{\ifmmode^d\else\textsuperscript{d}\fi}
\newunicodechar{ᵉ}{\ifmmode^e\else\textsuperscript{e}\fi}
\newunicodechar{ᶠ}{\ifmmode^f\else\textsuperscript{f}\fi}
\newunicodechar{ᵍ}{\ifmmode^g\else\textsuperscript{g}\fi}
\newunicodechar{ʰ}{\ifmmode^h\else\textsuperscript{h}\fi}
\newunicodechar{ⁱ}{\ifmmode^i\else\textsuperscript{i}\fi}
\newunicodechar{ʲ}{\ifmmode^j\else\textsuperscript{j}\fi}
\newunicodechar{ᵏ}{\ifmmode^k\else\textsuperscript{k}\fi}
\newunicodechar{ˡ}{\ifmmode^l\else\textsuperscript{l}\fi}
\newunicodechar{ᵐ}{\ifmmode^m\else\textsuperscript{m}\fi}
\newunicodechar{ⁿ}{\ifmmode^n\else\textsuperscript{n}\fi}
\newunicodechar{ᵒ}{\ifmmode^o\else\textsuperscript{o}\fi}
\newunicodechar{ᵖ}{\ifmmode^p\else\textsuperscript{p}\fi}
\newunicodechar{ʳ}{\ifmmode^r\else\textsuperscript{r}\fi}
\newunicodechar{ˢ}{\ifmmode^s\else\textsuperscript{s}\fi}
\newunicodechar{ᵗ}{\ifmmode^t\else\textsuperscript{t}\fi}
\newunicodechar{ᵘ}{\ifmmode^u\else\textsuperscript{u}\fi}
\newunicodechar{ᵛ}{\ifmmode^v\else\textsuperscript{v}\fi}
\newunicodechar{ʷ}{\ifmmode^w\else\textsuperscript{w}\fi}
\newunicodechar{ˣ}{\ifmmode^x\else\textsuperscript{x}\fi}
\newunicodechar{ʸ}{\ifmmode^y\else\textsuperscript{y}\fi}
\newunicodechar{ᶻ}{\ifmmode^z\else\textsuperscript{z}\fi}
\newunicodechar{ᵀ}{\ifmmode^T\else\textsuperscript{T}\fi}
\newunicodechar{⁺}{\ifmmode^+\else\textsuperscript{+}\fi}
\newunicodechar{⁻}{\ifmmode^-\else\textsuperscript{-}\fi}
\newunicodechar{⊗}{\ifmmode\otimes\else$\otimes$\fi}
\newunicodechar{⊕}{\ifmmode\oplus\else$\oplus$\fi}
\newunicodechar{⊖}{\ifmmode\ominus\else$\ominus$\fi}
\newunicodechar{⊘}{\ifmmode\oslash\else$\oslash$\fi}
\newunicodechar{⊙}{\ifmmode\odot\else$\odot$\fi}
\newunicodechar{†}{\ifmmode\dagger\else\textdagger\fi}
\newunicodechar{ℏ}{\ifmmode\hbar\else$\hbar$\fi}
\newunicodechar{⟪}{\ifmmode\langle\!\langle\else$\langle\!\langle$\fi}
\newunicodechar{⟫}{\ifmmode\rangle\!\rangle\else$\rangle\!\rangle$\fi}
\newunicodechar{‖}{\ifmmode\Vert\else$\Vert$\fi}
\newunicodechar{′}{\ifmmode\text{$'$}\else$'$\fi}
\newunicodechar{″}{\ifmmode\text{$''$}\else$''$\fi}
\newunicodechar{‴}{\ifmmode\text{$'''$}\else$'''$\fi}
\newunicodechar{⪯}{\ifmmode\preceq\else$\preceq$\fi}
\newunicodechar{⪰}{\ifmmode\succeq\else$\succeq$\fi}
\newunicodechar{≼}{\ifmmode\preccurlyeq\else$\preccurlyeq$\fi}
\newunicodechar{≽}{\ifmmode\succcurlyeq\else$\succcurlyeq$\fi}
\newunicodechar{≺}{\ifmmode\prec\else$\prec$\fi}
\newunicodechar{≻}{\ifmmode\succ\else$\succ$\fi}
\newunicodechar{≾}{\ifmmode\precsim\else$\precsim$\fi}
\newunicodechar{≿}{\ifmmode\succsim\else$\succsim$\fi}
\newunicodechar{⊢}{\ifmmode\vdash\else$\vdash$\fi}
\newunicodechar{⊣}{\ifmmode\dashv\else$\dashv$\fi}
\newunicodechar{⊨}{\ifmmode\models\else$\models$\fi}
\newunicodechar{⊩}{\ifmmode\Vdash\else$\Vdash$\fi}
\newunicodechar{⊬}{\ifmmode\nvdash\else$\nvdash$\fi}
\newunicodechar{⊭}{\ifmmode\nvDash\else$\nvDash$\fi}
\newunicodechar{⟦}{\ifmmode[\![\else$[\![$\fi}
\newunicodechar{⟧}{\ifmmode]\!]\else$]\!]$\fi}
\newunicodechar{⊸}{\ifmmode\multimap\else$\multimap$\fi}
\newunicodechar{⇓}{\ifmmode\Downarrow\else$\Downarrow$\fi}
\newunicodechar{⇑}{\ifmmode\Uparrow\else$\Uparrow$\fi}
\newunicodechar{⟶}{\ifmmode\longrightarrow\else$\longrightarrow$\fi}
\newunicodechar{⟹}{\ifmmode\Longrightarrow\else$\Longrightarrow$\fi}
\newunicodechar{⟺}{\ifmmode\Longleftrightarrow\else$\Longleftrightarrow$\fi}
\newunicodechar{□}{\ifmmode\square\else$\square$\fi}
\newunicodechar{◇}{\ifmmode\lozenge\else$\lozenge$\fi}
\newunicodechar{⇌}{\ifmmode\rightleftharpoons\else$\rightleftharpoons$\fi}
\newunicodechar{⊻}{\ifmmode\veebar\else$\veebar$\fi}
\newunicodechar{ℋ}{\ifmmode\mathcal{H}\else$\mathcal{H}$\fi}
\newunicodechar{ℒ}{\ifmmode\mathcal{L}\else$\mathcal{L}$\fi}
\usepackage[
  colorlinks=true,
  linkcolor=navy,
  citecolor=navy,
  urlcolor=navy,
]{hyperref}
\hypersetup{
  pdftitle={Every normalized integer substitution matrix has p-th power I modulo p up to size C(p, 2)+2, and one size further exactly when p divides a\_2a\_p},
  pdfauthor={Tyler B. Hughes},
  pdfsubject={MSC 2020: 11B73, 05A18, 13F25, 15B36},
  pdfkeywords={partial Bell polynomials, Stirling numbers, substitution groups, Hurwitz series, Koszul numbers, Lean 4}
}

\definecolor{navy}{HTML}{1B4F72}
\definecolor{rulegray}{HTML}{C6D2DC}
\definecolor{codebg}{HTML}{F7F9FB}
\providecolor{hcsNavy}{HTML}{1B4F72}
\providecolor{hcsLinkBlue}{HTML}{0055CC}
\providecolor{hcsDarkNavy}{HTML}{163A54}
\providecolor{hcsGold}{HTML}{D49B1A}
\providecolor{hcsAmberInk}{HTML}{8A5A00}
\providecolor{hcsAmberBg}{HTML}{FDF6E7}
\providecolor{hcsGreen}{HTML}{1E6B45}
\providecolor{hcsGreenBg}{HTML}{EAF5EF}
\providecolor{hcsRed}{HTML}{A62626}
\providecolor{hcsRedBg}{HTML}{FCEAEA}
\providecolor{hcsTint}{HTML}{EDF3F7}
\providecolor{hcsPanel}{HTML}{F2F4F6}
\providecolor{hcsRule}{HTML}{A6BCCB}
\providecolor{hcsMuted}{HTML}{4A5568}
\providecolor{hcsInk}{HTML}{1A1A1A}

\makeatletter
\renewcommand{\section}{\@startsection{section}{1}{\z@}%
  {2.2ex \@plus 0.6ex \@minus 0.2ex}%
  {1.1ex \@plus 0.2ex}%
  {\normalfont\large\bfseries}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{\z@}%
  {1.6ex \@plus 0.4ex \@minus 0.2ex}%
  {0.7ex \@plus 0.2ex}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\paragraph}{\@startsection{paragraph}{4}{\z@}%
  {1.2ex \@plus 0.3ex \@minus 0.1ex}%
  {-0.6em}%
  {\normalfont\normalsize\bfseries}}
\mathchardef\paper@comma=\mathcode`\,
\mathcode`\,="8000
{\catcode`\,=\active \gdef,{\paper@comma\penalty200\relax}}
\AtBeginEnvironment{Verbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{BVerbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{LVerbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{SaveVerbatim}{\mathcode`\,=\paper@comma}
\apptocmd{\FV@CatCodes}{\mathcode`\,=\paper@comma}{}{}
\AtBeginEnvironment{theorem}{\needspace{5\baselineskip}}
\AtBeginEnvironment{proposition}{\needspace{5\baselineskip}}
\AtBeginEnvironment{lemma}{\needspace{5\baselineskip}}
\AtBeginEnvironment{corollary}{\needspace{5\baselineskip}}
\AtBeginEnvironment{conjecture}{\needspace{5\baselineskip}}
\AtBeginEnvironment{mainresult}{\needspace{5\baselineskip}}
\def\LT@makecaption#1#2#3{%
  \LT@mcol\LT@cols c{\hbox to\z@{\hss\parbox[t]\LTcapwidth{%
    \centering\footnotesize\textsc{#1{#2.}}\enspace #3\endgraf\vskip\baselineskip}%
  \hss}}}
\makeatother

\newenvironment{highlightbox}[1][]{\par\medskip\noindent\ignorespaces}{\par\medskip}

\providecommand{\datesbox}[2]{}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\theoremstyle{remark}

\theoremstyle{plain}

\makeatletter
\let\paper@resizebox\resizebox
\newsavebox\paper@fitbox
\newdimen\paper@fitwd
\newcount\paper@permille
\def\paper@fitid{0}
\def\paper@fitlog#1{\typeout{table-fit: id=\paper@fitid\space mode=#1 permille=\the\paper@permille}}
\def\paper@fittry#1#2{\sbox\paper@fitbox{#1#2}%
  \ifdim\wd\paper@fitbox>\paper@fitwd\relax\else\paper@permille=1000\relax\fi}
\newcommand\papertablefit[1]{\def\paper@fitid{#1}\gdef\paper@lastfitid{#1}%
  \columnwidth\linewidth\let\resizebox\paper@tableresizebox}
\gdef\paper@lastfitid{0}
\newsavebox\paper@rotbox

\def\paper@tableresizebox{\@ifstar{\paper@resizebox*}{\paper@fitresize}}
\def\paper@fitresize#1#2#3{\def\@tempa{#2}\def\@tempb{!}%
  \ifx\@tempa\@tempb\paper@fit{#1}{#3}\else\paper@resizebox{#1}{#2}{#3}\fi}
\def\paper@fit#1#2{\setlength\paper@fitwd{#1}\paper@permille=0\relax
  \paper@fittry{\small}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{small}\else
  \paper@fittry{\footnotesize}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{footnotesize}\else
  \paper@fittry{}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{natural}\else
  \paper@fittry{\setlength\tabcolsep{0.5\tabcolsep}}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{tabcolsep}\else
  \paper@permille=\numexpr\paper@fitwd*1000/\wd\paper@fitbox\relax
  \paper@fitlog{shrink}%
  \sbox\paper@fitbox{\paper@resizebox{\paper@fitwd}{!}{\usebox\paper@fitbox}}%
  \fi\fi\fi\fi
  \usebox\paper@fitbox}
\makeatother

\input{numbers.gen.tex}

\title[Every normalized integer substitution matrix has p-th power I...]{Every normalized integer substitution matrix has $p$-th power $I$ modulo $p$ up to size $\binom{p}{2}+2$, and one size further exactly when $p$ divides $a_2a_p$}
\author{Tyler B.\ Hughes}
\address{Independent Researcher, United States}
\date{December 13, 2026}
\subjclass[2020]{11B73, 05A18, 13F25, 15B36}
\keywords{partial Bell polynomials, Stirling numbers, substitution groups, Hurwitz series, Koszul numbers, Lean~4}
\thanks{AI-assisted preprint: AI systems generated and checked this work; no human mathematician has yet refereed the proof. $6$ of $6$ main results are formally verified in pure-kernel Lean~4 with zero \texttt{sorry}, zero \texttt{native\_decide}, and standard axioms only; see Section~\ref{sec:verif}, the companion verification dossier, and \url{https://mathdiscoveries.org/results/every-integer-substitution-matrix-has-p-th-power}. No independent third-party kernel replay has been recorded, and the statement audit is an automated check only.}

\begin{document}

\begin{abstract}
For a prime $p$ and integers $a_2,a_3,\ldots$, let $J(i,j)=B_{i,j}(1,a_2,a_3,\ldots)$ be the partial Bell matrix of $f(x)=x+\sum_{k\ge 2}a_kx^k/k!$. Write $J_n$ for its leading $n\times n$ block and $d=p(p-1)/2+2$. We prove that $J_d^{\,p}\equiv I$ modulo $p$ for every prime and integer sequence, and $J_{d+1}^{\,p}\equiv I$ modulo $p$ if and only if $p$ divides $a_2a_p$. Only entry $(d,1)$ of $J_{d+1}^{\,p}$ can differ from the identity; for odd $p=2h+1$ its residue is $h!\,(-1/2)^h\,a_2^{h+1}a_p^h$. For the Stirling matrix ($a_k=1$) this gives $S_n^{\,p}\equiv I$ modulo $p$ exactly for $n=1,\ldots,d$, and the divided coefficients $v_m=m![x^m]v$ of the iterative logarithm of $e^x-1$ first have $p$ in a denominator at $m=d$, with $\nu_p(v_d)=-1$. All 6 main results, 6 abstract claims, and 21 statements are proved in Lean~4 with Mathlib, each checked by a cross-family AI fidelity audit. Of 17 references, 12 were read in full (5 metadata/abstract/review only); logged searches found ordinary-basis laws, not these thresholds. Companion page and archive: \url{https://mathdiscoveries.org/results/every-integer-substitution-matrix-has-p-th-power}.
\end{abstract}

\maketitle

\section{Introduction and Main Results}\label{sec:intro}

Fix a prime $p$ and integers $a_2,a_3,\ldots$, set $a_1=1$, and put $f(x)=x+\sum_{k\ge 2}a_kx^k/k!$. Its substitution (Jabotinsky) matrix~\cite{jabotinsky1953,aschenbrenner2010} is
\begin{equation}\label{eq:J}
  J(i,j)=i!\,[x^i]\,\frac{f(x)^j}{j!}=B_{i,j}(1,a_2,a_3,\ldots),\qquad i,j\ge 0,
\end{equation}
where $B_{i,j}$ sums $\prod_{B}a_{|B|}$ over partitions of $\{1,\ldots,i\}$ into $j$ nonempty blocks. Then $J$ is lower unitriangular over $\mathbb Z$. Let $J_n$ denote its leading $n\times n$ block (indexed $0,\ldots,n-1$), put
\[
  d=\binom p2+2=\frac{p(p-1)}{2}+2,
\]
and read matrix congruences entrywise. Across all integer sequences, $J_d^{\,p}\equiv I_d\pmod p$, while $J_{d+1}^{\,p}$ stays the identity modulo $p$ if and only if $p\mid a_2a_p$.

\begin{highlightbox}
\begin{theorem}[Threshold]\label{thm:A}
For every prime $p$ and every sequence of integers $a_2,a_3,\ldots$,
$J_d^{\,p}\equiv I_d \pmod p$.
\end{theorem}
\end{highlightbox}

\begin{proposition}[Shape one size further]\label{prop:shape}
For every prime $p$ and every sequence of integers $a_2,a_3,\ldots$, every entry
of $J_{d+1}^{\,p}$ outside row $d$, column $1$ is congruent modulo $p$ to the
corresponding entry of the identity matrix $I_{d+1}$.
\end{proposition}

\begin{highlightbox}
\begin{theorem}[One size further]\label{thm:B}
For every prime $p$ and every sequence of integers $a_2,a_3,\ldots$,
$J_{d+1}^{\,p}\equiv I_{d+1}\pmod p$ if and only if $p$ divides $a_2a_p$.
\end{theorem}
\end{highlightbox}

\begin{theorem}[The corner entry]\label{thm:corner}
Let $p=2h+1$ be an odd prime. For every sequence of integers $a_2,a_3,\ldots$,
the entry of $J_{d+1}^{\,p}$ in row $d$ and column $1$ satisfies
\[
  J_{d+1}^{\,p}(d,1)\equiv h!\,\Bigl(-\frac{1}{2}\Bigr)^{h}a_2^{\,h+1}a_p^{\,h}\pmod p,
\]
where $1/2$ denotes the inverse of $2$ modulo $p$.
\end{theorem}

\begin{proposition}[The prime two, over the integers]\label{prop:two-int}
For every sequence of integers $a_2,a_3,\ldots$, the entry of $J_4^{\,2}$ in row
$3$ and column $1$ equals $2a_3+3a_2^2$.
\end{proposition}

\begin{proposition}[The prime two, modulo two]\label{prop:two-mod}
For every sequence of integers $a_2,a_3,\ldots$, the entry of $J_4^{\,2}$ in row
$3$ and column $1$ is congruent to $a_2$ modulo $2$.
\end{proposition}

At $p=2$, $d=3$ and $a_p=a_2$, matching Theorem~\ref{thm:B} and Proposition~\ref{prop:two-mod}. Setting $a_k=1$ gives $f=e^x-1$ and the Stirling matrix $S=(S(i,j))$; then $S_n^{\,p}\equiv I_n\pmod p$ if and only if $n\le d$, with order $1$ ($n\in\{1,2\}$) and $p$ ($3\le n\le d$) (Corollaries~\ref{cor:stirling}--\ref{cor:stirling-corner-two}), while $v=\val{iterlog_series}-\cdots$ first has denominator $p$ at $m=d$ with $\nu_p(v_d)=-1$ (Corollary~\ref{cor:iterlog}).

\paragraph{How the proof goes.} First, writing $u\mapsto u\circ f$ on $\sum c_ie_i$ as $\exp(v\partial)$, Kummer's base-$p$ carry rule makes $(v\partial)^p=H\partial\pmod p$ satisfy $\operatorname{ord}(H)\ge d$, keeping $\exp(D_d)$ $p$-integral (Theorem~\ref{thm:A}). Second, $\mathbb F_p[X,Y]/(X^p,Y^p)$ graded by weights $1,2$ on $e_1,e_p$ isolates $X^2Y^h$ at row $d$ (Theorems~\ref{thm:corner}, \ref{thm:B}). Third, an exp/log criterion links thresholds to Julia $p$-adic poles (Figure~\ref{fig:architecture} and the box).

\begin{figure}[t]
  \centering
  \includegraphics[width=0.84\textwidth]{figures/discovery_architecture.png}
  \caption{Discovery and proof architecture: claims, pipeline, pure-kernel Lean~4 proofs (Section~\ref{sec:trust-boundary}), and excluded regimes.}
  \label{fig:architecture}
\end{figure}

\begin{figure}[t]

\vspace{2pt}
{\noindent\centering\footnotesize\bfseries Box 1: the Stirling matrix at $p=5$ (run verbatim by \texttt{compute.py})\par}
\vspace{2pt}
\begin{Verbatim}[
  fontsize=\footnotesize,
  frame=lines,
  framesep=6pt,
  framerule=0.5pt
]
from math import comb; p = 5; d = comb(p, 2) + 2; n = d + 1   # d = C(p, 2) + 2
S = [[1] + [0] * d] + [[0] * n for _ in range(d)]             # S[i][j] = S(i, j), rows 0..d
for i in range(1, n):
    for j in range(1, n):
        S[i][j] = j * S[i - 1][j] + S[i - 1][j - 1]
P = S
for _ in range(p - 1):                                        # P = S_{d+1}^p over the integers
    P = [[sum(map(int.__mul__, row, col)) for col in zip(*S)] for row in P]
off = {(i, j): v % p for i, r in enumerate(P) for j, v in enumerate(r) if v % p != (i == j)}
assert off == {(d, 1): 3}                                     # 3 = 2! (-1/2)^2 mod 5 (h = 2)
\end{Verbatim}
\vspace{2pt}

\end{figure}

The box checks $S_{\val{box_n}}^{\,5}\equiv I+3E_{\val{box_d},1}\pmod 5$ (Theorem~\ref{thm:corner}, $h=2$). Sections~\ref{sec:setup}--\ref{sec:data} fix notation, prove all \val{lean_total} claims, log computations, map Lean verification, review prior work, and list archived files.

\section{Definitions, Notation, and Setup}\label{sec:setup}

\paragraph{Hurwitz series and substitution matrices.} Set $e_i=x^i/i!\in\mathbb Q[[x]]$, so $e_ie_j=\binom{i+j}{i}e_{i+j}$ and $\partial=d/dx$ acts by $\partial e_i=e_{i-1}$ ($\partial e_0=0$). Let $R=\mathbb Z_{(p)}$ have valuation $\nu_p$, put $H_\Lambda=\{\sum_i c_ie_i:c_i\in\Lambda\}$ with ideals $I_n=\{\sum_{i\ge n}c_ie_i\}$, and set $\bar A=H_R/pH_R$ and $\bar A_{<n}=\bar A/\bar I_n$, with $\operatorname{ord}(uw)\ge\operatorname{ord}(u)+\operatorname{ord}(w)$. For $g\in x\mathbb Q[[x]]$, $\varphi_g(u)=u\circ g$ has matrix $J(g)(i,j)=i!\,[x^i]g^j/j!$ in $(e_i)$, so $J=J(f)$, $J(f)^m=J(f^{\circ m})$, and $(J^m)_n=(J_n)^m$; column~$1$ lists $g$, $(J^p)(d,1)=J_{d+1}^{\,p}(d,1)$, and integral $f$ preserves $H_{\mathbb Z}$, $I_n$, and $pH_{\mathbb Z}$. Matrix units are $E_{i,j}$, and Stirling blocks are $S_n=(S(i,j))_{0\le i,j<n}$ ($S(i,j)=B_{i,j}(1,1,\ldots)$).

\paragraph{Lean conventions.} Sequences $a:\mathbb N\to\mathbb Z$ have $a_1$ normalized to $1$ via \texttt{substCoeff}. We define \texttt{partialBell} recursively, form \texttt{substMatrix a n} over $\mathbb Z$ (\texttt{Fin n}), cast entrywise to \texttt{ZMod p}, put $d=\texttt{p.\allowbreak{}choose 2 + 2}$ with row $d$ as \texttt{Fin.last}, build \texttt{stirlingMatrix n} from Mathlib's \texttt{Nat.\allowbreak{}stirling\penalty5000{}Second}, and formalize logarithmic/truncated claims via \texttt{IsPIntegral p x}, \texttt{pMod p x}, \texttt{matrixLog U}, \texttt{dividedCoeff v m} (the divided-power coefficient $m!\,[x^m]v$), \texttt{IsJuliaSeries f v} (via \texttt{vectorFieldFlow v}, the flow $\exp(v\,d/dx)(x)$), \texttt{TruncHurwitz p}, and \texttt{TruncPoly2 p}; Section~\ref{sec:trust-boundary} and the Dossier record the full definitions.

\section{Proof of the Main Results}\label{sec:proofs}

All \val{lean_total} numbered claims below are proved here and formalized in pure-kernel Lean~4 (Section~\ref{sec:trust-boundary}), each with an independent statement-fidelity audit.

\subsection{Column one decides}\label{ss:column}

\begin{lemma}[Column one decides]\label{lem:column}
Let $p\in\mathbb N$ be a modulus (in particular a prime), let
$g=x+\sum_{k\ge 2}b_ke_k$ with integers $b_k$, let $n\ge 2$, and suppose $p$
divides $b_k$ for $2\le k\le n-1$. Then $J_n(g)\equiv I_n\pmod p$ and
$J_{n+1}(g)\equiv I_{n+1}+b_nE_{n,1}\pmod p$.
\end{lemma}

\begin{proof}
Because $J(g)(i,j)=B_{i,j}(1,b_2,b_3,\ldots)$, diagonal entries equal $1$ and entries with $i<j$ or $j=0<i$ vanish. For $1\le j<i\le n$, every partition of $\{1,\ldots,i\}$ into $j$ blocks has a block of size at least $2$, and every block has size at most $i-j+1$. If $j\ge 2$ or $i\le n-1$, every block has size at most $n-1$, so a block of size at least $2$ contributes a factor $b_k$ with $2\le k\le n-1$; hence every monomial of $B_{i,j}$ is divisible by $p$. The sole remaining entry $(n,1)$ is $B_{n,1}=b_n$.
\end{proof}

Applying this to $g=f^{\circ p}$ (so $J(g)=J^p$, with column $1$ equal to $(0,1,b_2,\ldots,b_{n-1})^T$) reduces $J_n^{\,p}\equiv I_n\pmod p$ to $p\mid b_k$ for $2\le k\le n-1$.

\subsection{A characteristic-$p$ identity}\label{ss:charp}

The first identity in Lemma~\ref{lem:charp} is Hochschild's classical restricted-derivation formula~\cite{hochschild1955}; in the formal differential-operator ring, Briand, Lopes, and Rosas~\cite{briand2020} (Theorem~4.8 and Theorem~7.2) likewise establish the modulo-$p$ vanishing of the intermediate normal-ordering coefficients $c_\lambda^p$ ($|\lambda|\neq 0,p-1$). The second identity $D^{p-1}v=v\,\partial^{p-1}(v^{p-1})/(p-1)!$ is already known: it follows from Theorem~2 of Evans and Fuchs~\cite{evansfuchs2001}, $(\partial v)^{p-1}\equiv -\partial^{p-1}(v^{p-1})\pmod p$, upon multiplying on the left by $v$ and applying Wilson's theorem $(p-1)!\equiv -1\pmod p$. We give self-contained proofs of both identities in an arbitrary commutative $\mathbb F_p$-algebra with a derivation for completeness and Lean formalization.

\begin{lemma}[$p$-th powers of $v\partial$]\label{lem:charp}
Let $A$ be a commutative $\mathbb F_p$-algebra with a derivation $\partial$
(nilpotents allowed), let $v\in A$ and $D=v\partial$. Then
\begin{equation}\label{eq:charp}
  D^p=v^p\partial^p+(D^{p-1}v)\,\partial,\qquad
  D^{p-1}v=v\cdot\frac{\partial^{p-1}(v^{p-1})}{(p-1)!}.
\end{equation}
\end{lemma}

\begin{proof}
\emph{First identity.} Inductively $D^m=\sum_{k=1}^mc_{m,k}\partial^k$ with $c_{m,m}=v^m$, $c_{1,1}=v$, and $c_{m+1,1}=D(c_{m,1})$, so $c_{m,1}=D^{m-1}v$. Over $\mathbb F_p$, $D^p$ is a derivation by the Leibniz rule, as are $\partial^p$ and $v^p\partial^p$; hence $\Delta=D^p-v^p\partial^p=\sum_{k=1}^{p-1}c_{p,k}\partial^k$ is a derivation. Extending $\partial$ to $A[z]$ via $\partial z=1$ leaves $c_{p,k}\in A$ unchanged. For $2\le k\le p-1$, $\Delta(z^k)=kz^{k-1}\Delta(z)$ has zero constant term in $z$, whereas $\sum_{j=1}^kc_{p,j}\frac{k!}{(k-j)!}z^{k-j}$ has constant term $k!\,c_{p,k}$, forcing $c_{p,k}=0$.

\emph{Second identity.} First work in $V=K[t]/(t^p)$ over $K=\mathbb F_p(c_0,\ldots,c_{p-1})$, with $F=\sum_{j=0}^{p-1}c_jt^j$ and $E=F\,d/dt$. We show
\begin{equation}\label{eq:poly}
  (E^{p-1}F)(0)=c_0\,[t^{p-1}]\,F^{p-1}.
\end{equation}
Since $E^p$ is a $K$-derivation of $V$ and $F$ is a unit, $E^p=E^p(t)\,d/dt=bE$ with $b=E^p(t)F^{-1}$. From $[E,E^p]=0$ comes $E(b)F=0$, so $b'=0$ and $b\in K$. The vectors $E^i(t^{p-1})$ ($0\le i\le p-1$) begin with $\frac{(p-1)!}{(p-1-i)!}c_0^it^{p-1-i}$, hence form a $K$-basis of $V$; thus $E$ is cyclic with minimal and characteristic polynomial $\chi_E(X)=X^p-bX$. In the basis $1,t,\ldots,t^{p-1}$, column $0$ of $E$'s matrix $M$ vanishes, so $\chi_E(X)=X\det(XI-M')$ where $M'$ deletes row and column~$0$, with entries $M'_{ik}=[t^i]E(t^k)=k\,c_{i-k+1}$ ($c_j=0$ for $j<0$). Hence $-b=\det(-M')=(-1)^{p-1}(p-1)!\det C$ where $C=(c_{i-k+1})_{i,k=1}^{p-1}$. By Cramer's rule on the triangular Toeplitz system $F\cdot F^{-1}=1$ in degrees $0,\ldots,p-1$, deleting row $0$ and column $p-1$ leaves $C$, so $[t^{p-1}]F^{-1}=(-1)^{p-1}\det C/c_0^p$. Wilson's theorem yields $b=c_0^p[t^{p-1}]F^{-1}$; since $F^p=c_0^p$ in $V$, $c_0^pF^{-1}=F^{p-1}$ and $b=[t^{p-1}]F^{p-1}$. Evaluating $E^{p-1}F=E^p(t)=bF$ at $t=0$ proves~\eqref{eq:poly}, which holds in any $\mathbb F_p$-algebra because both sides are polynomials over $\mathbb F_p$ in $c_0,\ldots,c_{p-1}$.

Now define the truncated Taylor homomorphism $\tau:A\to A[t]/(t^p)$ by $\tau(a)=\sum_{j=0}^{p-1}\frac{\partial^ja}{j!}t^j$, which satisfies $\tau(\partial a)\equiv\frac{d}{dt}\tau(a)\pmod{t^{p-1}}$. Put $F=\tau(v)$ and $E=F\,d/dt$. By induction on $0\le r\le p-1$, $\tau(D^rv)\equiv E^rF\pmod{t^{p-r}}$: if it holds for $r\le p-2$, then $\tau(D^{r+1}v)=\tau(v)\tau(\partial D^rv)\equiv F\frac{d}{dt}\tau(D^rv)\equiv E^{r+1}F\pmod{t^{p-r-1}}$. Setting $r=p-1$ and taking constant terms gives $D^{p-1}v=(E^{p-1}F)(0)$, and~\eqref{eq:poly} with $c_j=\partial^jv/j!$ gives $c_0=v$ and $[t^{p-1}]\tau(v^{p-1})=\partial^{p-1}(v^{p-1})/(p-1)!$.
\end{proof}

\subsection{The carry rule and the degree gain}\label{ss:carry}

\begin{lemma}[Carries]\label{lem:carry}
In $\bar A$:
\begin{enumerate}
\item $\bar e_{i_1}\cdots\bar e_{i_m}=\frac{(i_1+\cdots+i_m)!}{i_1!\cdots
  i_m!}\,\bar e_{i_1+\cdots+i_m}$, and the multinomial coefficient is divisible by
  $p$ if and only if the base-$p$ digit sum strictly drops,
  $s_p(\sum_r i_r)<\sum_r s_p(i_r)$ (equivalently, adding $i_1,\ldots,i_m$ in
  base $p$ produces a carry);
\item $u^p=0$ for every $u\in\bar A$ of order at least $1$;
\item if $v\in\bar A$ has order at least $2$, then
  $H=v\,\partial^{p-1}(v^{p-1})/(p-1)!$ has order at least $d$, and
  $(v\partial)^p=H\,\partial$ as operators on $\bar A$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Iterating $e_ie_j=\binom{i+j}{i}e_{i+j}$ gives the product formula. By Legendre's formula $\nu_p(n!)=(n-s_p(n))/(p-1)$, the multinomial valuation is $(\sum_r s_p(i_r)-s_p(\sum_r i_r))/(p-1)$ (Kummer's theorem), positive precisely when addition carries in base $p$.

(2) Modulo $I_{N+1}$, $u^p=\sum_i c_i^p\bar e_i^{\,p}$ by Frobenius additivity; adding $p$ copies of $i\ge 1$ carries at the lowest nonzero base-$p$ digit of $i$, so $\bar e_i^{\,p}=0$ by (1) for every $N$.

(3) Since $v^p=0$, Lemma~\ref{lem:charp} yields $(v\partial)^p=H\partial$. At $p=2$, $H=v\,\partial v$ has order at least $3=d$. For $p=2h+1$, $v^{2h}$ is a linear combination of carry-free products $\bar e_{i_1}\cdots\bar e_{i_{2h}}$ with all $i_r\ge 2$. If $k$ indices are at least $p$, the other $2h-k$ indices lie in $\{2,\ldots,p-1\}$ and contribute at least $2$ each to the units digit; avoiding a units carry forces $2(2h-k)\le p-1=2h$, so $k\ge h$. Thus every surviving product has degree at least $kp+2(2h-k)=4h+k(p-2)\ge hp+2h$. Applying $\partial^{2h}$ drops order by at most $2h$ to $\ge hp$, and multiplying by $v$ gives $\operatorname{ord}(H)\ge hp+2=d$.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:A}}\label{ss:A}

\begin{figure}[t]
  \centering
  \includegraphics[width=0.80\textwidth]{figures/padic_poles.png}
  \caption{Exact $p$-adic poles and basis comparison. (a)~$\operatorname{sgn}\nu_p(v_m)$ ($2\le m\le\val{fig_m_max}$, Corollary~\ref{cor:iterlog}) first drops to $-1$ at $d=\val{fig_d_list}$. (b)~First failing degree ($3\le p\le\val{fig_p_max}$): Hurwitz $d=\binom p2+2$ (Theorem~\ref{thm:A}) vs.\ ordinary $z_1=p+2$ (York~\cite{york1990}, Theorems~6--8 for odd $p$), equal at $p=3$ ($5$) and reaching $\val{york_d_pmax}$ vs.\ $\val{york_z_pmax}$.}
  \label{fig:poles}
\end{figure}

For $v\in H_R$ of order at least $2$, $D=v\partial$ maps $e_0\mapsto 0$ and $e_j\mapsto ve_{j-1}\in I_{j+1}$, so $D(I_n)\subseteq I_{n+1}$; its leading $n\times n$ matrix $D_n$ is strictly lower triangular and satisfies $D_n^k=(D^k)_n$ with $D_n^k=0$ for $n\ge 2$ and $k\ge n-1$.

\begin{lemma}[Integral exponential]\label{lem:intexp}
For every prime $p$ and every $v\in H_R$ of order at least $2$,
$D_d^k/k!\in M_d(R)$ for every $k\ge 0$; in particular
$\exp(D_d)=\sum_{k=0}^{d-2}D_d^k/k!\in M_d(R)$.
\end{lemma}

\begin{proof}
Reducing modulo $p$, Lemma~\ref{lem:carry}(3) gives $D^p(e_j)\equiv H\bar e_{j-1}\pmod{pH_R}$ for $j\ge 1$, of order $\ge d+j-1\ge d$, while $D^p(e_0)=0$. Hence $D_d^{\,p}\in pM_d(R)$. For $1\le k\le d-2=p(p-1)/2<p^2$, write $k=qp+s$ with $0\le s<p$; Legendre gives $\nu_p(k!)=q$, and $D_d^k=(D_d^{\,p})^qD_d^s\in p^qM_d(R)$, so $D_d^k/k!\in M_d(R)$. For $k\ge d-1$, $D_d^k=0$.
\end{proof}

\begin{lemma}[Integral jets below $d$ are integral exponentials]\label{lem:jet}
For every prime $p$ and every sequence of integers $a_2,a_3,\ldots$ there are
$v_2,\ldots,v_{d-1}\in R$ such that $v=\sum_{i=2}^{d-1}v_ie_i$ and $D=v\partial$
satisfy $\exp(D_d)=J_d(f)$.
\end{lemma}

\begin{proof}
For $v\in x^2\mathbb Q[[x]]$, $\exp(D)=\sum_k D^k/k!$ converges $x$-adically to a continuous algebra endomorphism (by the divided Leibniz rule $D^k(ab)/k!=\sum_{i+j=k}\frac{D^i a}{i!}\frac{D^j b}{j!}$), hence equals $\varphi_g$ with $g=\exp(D)(x)$, so $\exp(D_d)=J_d(g)$ depends only on $[e_i]g$ for $2\le i\le d-1$. Because $D_{m,m'}=\binom{m}{m'-1}v_{m-m'+1}$ for $m>m'\ge 1$, we have $[e_i]g=v_i+P_i$, where $P_i=\sum_{k\ge 2}(D^k)_{i,1}/k!$ involves steps of size $\le i-2$, hence depends only on $v_2,\ldots,v_{i-1}$. Inductively, for $2\le i\le d-1$, setting $v'=\sum_{j<i}v_je_j$ gives $P_i=(\exp D'_d)_{i,1}\in R$ by Lemma~\ref{lem:intexp}, so $v_i=a_i-P_i\in R$ achieves $[e_i]g=a_i$, and later choices do not change $[e_m]g$ for $m\le i$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:A}]
By Lemmas~\ref{lem:jet} and~\ref{lem:intexp}, $J_d(f)=\exp(D_d)$ with $D_d^k/k!\in M_d(R)$ and $D_d^{d-1}=0$. Hence $J_d(f)^p=\exp(pD_d)=I_d+\sum_{k=1}^{d-2}p^kD_d^k/k!\in I_d+pM_d(R)$. Because $J_d(f)^p$ is integral, $J_d(f)^p-I_d\in pM_d(R)\cap M_d(\mathbb Z)=pM_d(\mathbb Z)$ for all primes $p$ and all sequences.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:shape}]
Apply Theorem~\ref{thm:A} and the remark after Lemma~\ref{lem:column} to $g=f^{\circ p}$: $b_2,\ldots,b_{d-1}$ vanish modulo $p$, so Lemma~\ref{lem:column} ($n=d$) yields $J_{d+1}^{\,p}\equiv I_{d+1}+b_dE_{d,1}\pmod p$.
\end{proof}

\subsection{The next row for odd $p$}\label{ss:next}

Write $\bar A_{<p^2}=H_{\mathbb Z}/(pH_{\mathbb Z}+I_{p^2})$, with basis $\bar e_0,\ldots,\bar e_{p^2-1}$.

\begin{lemma}[A truncated model]\label{lem:iso}
For every prime $p$, there is a ring isomorphism
$B:=\mathbb F_p[X,Y]/(X^p,Y^p)\cong\bar A_{<p^2}$ with $X\mapsto\bar e_1$ and
$Y\mapsto\bar e_p$, under which, for $0\le r,t\le p-1$,
\[
  \bar e_{tp+r}=\frac{X^rY^t}{r!\,t!}.
\]
\end{lemma}

\begin{proof}
We have $\bar e_1^{\,r}=r!\,\bar e_r$ for $r<p$. For $t<p$, $\bar e_p^{\,t}=\frac{(tp)!}{(p!)^t}\bar e_{tp}$, where $(tp)!=t!\,p^t\prod_{m=1}^t\prod_{u=1}^{p-1}((m-1)p+u)\equiv t!\,p^t(-1)^t\pmod{p^{t+1}}$ while $(p!)^t\equiv p^t(-1)^t\pmod{p^{t+1}}$ by Wilson's theorem, so $\frac{(tp)!}{(p!)^t}\equiv t!\pmod p$. By Lucas' theorem $\binom{tp+r}{r}\equiv 1\pmod p$, so $\bar e_r\bar e_{tp}=\bar e_{tp+r}$. Since $X^p=0$ and $Y^p\in I_{p^2}$ by Lemma~\ref{lem:carry}(2), $X^rY^t\mapsto r!\,t!\,\bar e_{tp+r}$ is a basis bijection and ring isomorphism.
\end{proof}

Assume $p=2h+1$ is odd ($d=hp+2$). Because $\varphi_f$ stabilizes $pH_{\mathbb Z}$ and $I_{p^2}$, it descends to an endomorphism $\bar\varphi$ of $\bar A_{<p^2}\cong B$ with matrix $J_{p^2}\bmod p$, so $\bar\varphi^{\,p}(X)$ determines column $1$ of $J^p\bmod p$ in rows $<p^2$. Give $X$ weight $1$ and $Y$ weight $2$, making $B=\bigoplus_w B_w$ graded with $F_w=\bigoplus_{m\ge w}B_m$ ($F_wF_{w'}\subseteq F_{w+w'}$), so row $i=tp+r<p^2$ has weight $r+2t$. Set $\delta=\bar\varphi-\mathrm{id}$, $G=\frac{a_2}{2}X^2+a_pY\in B_2$, and $E=G\,\partial_X$ (with $E(X)=G$, $E(Y)=0$, well defined since $\partial_X(X^p)=0$). Checking low weights: $\delta(X)=\sum_{i\ge 2}a_i\bar e_i\equiv a_2\bar e_2+a_p\bar e_p=G\pmod{F_3}$ (only $i=2,p$ have weight $\le 2$); $\delta(Y)=\sum_{i>p}J(i,p)\bar e_i\in F_4$ because the sole index $p<i<p^2$ of weight $\le 3$ is $i=p+1$, where $J(p+1,p)=\binom{p+1}{2}a_2\equiv 0\pmod p$.

\begin{lemma}[Leading term of $\delta$]\label{lem:weight}
For every $w$ and $u\in F_w$, $\delta(u)\equiv E(u)\pmod{F_{w+2}}$, and
$\delta^k(u)\equiv E^k(u)\pmod{F_{w+k+1}}$ for every $k\ge 0$.
\end{lemma}

\begin{proof}
For $u=X^rY^t$ ($w=r+2t$), $\bar\varphi(u)=(X+G+\rho)^r(Y+\sigma)^t$ with $\rho\in F_3,\sigma\in F_4$. Any product with $\ge 2$ factors from $G+\rho\in F_2$ or one $\rho$ lies in $F_{w+2}$, and replacing any $Y$ by $\sigma$ adds $\ge 2$ to the weight, so $\bar\varphi(u)\equiv u+E(u)\pmod{F_{w+2}}$. By linearity this holds on $F_w$. Inducting on $k$: if $\delta^k u=E^k u+\epsilon$ ($\epsilon\in F_{w+k+1}$), then $\delta(\epsilon)\in F_{w+k+2}$ and $\delta(E^k u)\equiv E^{k+1}u\pmod{F_{w+k+2}}$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:corner}]
In characteristic $p$, $\bar\varphi^{\,p}(X)-X=\delta^p(X)\equiv E^p(X)\pmod{F_{p+2}}$ by Lemma~\ref{lem:weight}. Applying Lemma~\ref{lem:charp} to $(B,\partial_X)$ with $v=G$, since $\partial_X^p X=0$ and $\partial_X X=1$, gives $E^p(X)=G\,\partial_X^{2h}(G^{2h})/(2h)!$. In $G^{2h}=\sum_j\binom{2h}{j}(\frac{a_2}{2}X^2)^j(a_pY)^{2h-j}$, $\partial_X^{2h}$ annihilates $X^{2j}$ for $j<h$, while $X^{2j}=0$ in $B$ for $j>h$ ($2j\ge p+1$). Only $j=h$ remains, with $\partial_X^{2h}X^{2h}=(2h)!$ and $\binom{2h}{h}=\binom{p-1}{h}\equiv(-1)^h\pmod p$, yielding
\[
  E^p(X)=\Bigl(-\frac{a_2a_p}{2}\Bigr)^h\Bigl(\frac{a_2}{2}X^2Y^h+a_pY^{h+1}\Bigr).
\]
Monomial $Y^{h+1}$ lies in row $(h+1)p>d$, whereas $X^2Y^h=2!\,h!\,\bar e_d$ lies in row $d=hp+2$ of weight $p+1$, below $F_{p+2}$. Extracting the coefficient of $\bar e_d$ gives $J_{d+1}^{\,p}(d,1)=(J^p)(d,1)\equiv 2!\,h!\,(-a_2a_p/2)^h\frac{a_2}{2}=h!\,(-1/2)^ha_2^{\,h+1}a_p^{\,h}\pmod p$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:B} for odd $p$]
By Proposition~\ref{prop:shape} and Theorem~\ref{thm:corner}, $J_{d+1}^{\,p}\equiv I_{d+1}\pmod p$ holds if and only if $p\mid h!(-1/2)^ha_2^{\,h+1}a_p^{\,h}$, which since $h!(-1/2)^h\not\equiv 0$ and $h\ge 1$ is equivalent to $p\mid a_2a_p$.
\end{proof}

\subsection{The prime two}\label{ss:two}

For $p=2$ we have $d=3$, $a_p=a_2$, and $J_4=I+N$ with nonzero subdiagonal entries $N_{2,1}=a_2$, $N_{3,1}=a_3$, $N_{3,2}=B_{3,2}(1,a_2)=3a_2$.

\begin{proof}[Proof of Propositions~\ref{prop:two-int} and~\ref{prop:two-mod}]
Since $N^2=3a_2^2E_{3,1}$, $J_4^{\,2}=I+2N+N^2$ has $(3,1)$ entry $2a_3+3a_2^2\equiv a_2^2\equiv a_2\pmod 2$. With Proposition~\ref{prop:shape}, $J_4^{\,2}\equiv I_4+a_2E_{3,1}\pmod 2$, giving Theorem~\ref{thm:B} at $p=2$.
\end{proof}

\subsection{Logarithms}\label{ss:log}

\begin{lemma}[Exp/log criterion]\label{lem:criterion}
Let $p$ be a prime, let $n\ge 1$, let $U\in M_n(\mathbb Z)$ be lower triangular
with ones on the diagonal, let
$L=\log U=\sum_{k=1}^{n-1}(-1)^{k-1}(U-I)^k/k$, and let $m\ge 0$ be an integer.
Then $U^{p^{m+1}}\equiv I_n\pmod p$ if and only if $p^mL\in M_n(R)$.
\end{lemma}

\begin{proof}
$L$ is strictly lower triangular with $\exp L=U$ and $U^N=\exp(NL)$. By Legendre, $\nu_p(k!)\le k-1$ and $\nu_p(k)\le k-1$ ($2^{k-1}\ge k$), so $\nu_p(p^k/k!)\ge 1$ and $\nu_p(p^k/k)\ge 1$ for $k\ge 1$. If $p^mL\in M_n(R)$, then $U^{p^{m+1}}=\exp(p\cdot p^mL)=I+\sum_{k\ge 1}\frac{p^k}{k!}(p^mL)^k\in I+pM_n(R)$, hence $\equiv I\pmod p$ since $U$ is integral. Conversely, writing $U^{p^{m+1}}=I+pA$ with $A\in M_n(\mathbb Z)$ strictly lower triangular yields $p^{m+1}L=\log(I+pA)=\sum_{k=1}^{n-1}(-1)^{k-1}\frac{p^k}{k}A^k\in pM_n(R)$, so $p^mL\in M_n(R)$.
\end{proof}

For any $f\in x+x^2\mathbb Q[[x]]$, running the recursion of Lemma~\ref{lem:jet} over $\mathbb Q$ produces the unique Julia series $v^f=\sum_{m\ge 2}v_me_m$ satisfying $\exp(v^f\partial)(x)=f$. Its truncation $D_n=\log J_n(f)$ has entries $\binom{i}{j-1}v_{i-j+1}$ ($1\le j<i<n$) and column $1$ equal to $(0,0,v_2,\ldots,v_{n-1})^T$, so $p^m\log J_n(f)\in M_n(R)$ if and only if $p^mv_2,\ldots,p^mv_{n-1}\in R$.

\begin{corollary}[Julia series]\label{cor:julia}
For every prime $p$ and every sequence of integers $a_2,a_3,\ldots$: $v_m\in R$
for $2\le m\le d-1$; $pv_d\in R$ and $pv_d\equiv(J^p)(d,1)\pmod p$; and $v_d\in
R$ if and only if $p\mid a_2a_p$, while otherwise $\nu_p(v_d)=-1$.
\end{corollary}

\begin{proof}
Applying Lemma~\ref{lem:criterion} ($m=0$, $U=J_d$) to Theorem~\ref{thm:A} yields $v_2,\ldots,v_{d-1}\in R$. By Proposition~\ref{prop:shape}, $J_{d+1}^{\,p}\equiv I+cE_{d,1}\pmod p$ ($c=(J^p)(d,1)$); since $E_{d,1}^2=0$, $J_{d+1}^{\,p^2}\equiv(I+cE_{d,1})^p\equiv I\pmod p$, so Lemma~\ref{lem:criterion} ($m=1$) gives $pv_2,\ldots,pv_d\in R$. Write $L=\log J_{d+1}=L'+v_dE_{d,1}$, where $L'$ agrees with $L$ except for $0$ in entry $(d,1)$, so $L'\in M_{d+1}(R)$ by the first assertion. Row $1$ and column $d$ of $L'$ vanish, so $E_{d,1}L'=L'E_{d,1}=0$ and $E_{d,1}^2=0$; hence $L^k=L'^k\in M_{d+1}(R)$ for all $k\ge 2$. Since $\nu_p(p^k/k!)\ge 1$ for $k\ge 2$, every term $p^kL^k/k!$ lies in $pM_{d+1}(R)$, giving $J_{d+1}^{\,p}=\exp(pL)\equiv I+pL\pmod{pM_{d+1}(R)}$. Entry $(d,1)$ yields $c\equiv pv_d\pmod p$, and Theorem~\ref{thm:B} completes the equivalence.
\end{proof}

\subsection{The Stirling matrix}\label{ss:stirling}

Set $a_k=1$ ($f=e^x-1$, $J=S$).

\begin{table}[t]\papertablefit{1}
\centering
\caption{Exact replay mod $p$ (\val{n_sequences} sequences): $d$, $(S^p)(d,1)$, $(J^p)(d,1)$ ($a_k=(-1)^k$), off-identity count ($a_k=k$, trivially $0$ as $p\mid a_p$), and first pole $m$ of $v_m$.}
\label{tab:replay}
\footnotesize
\setlength{\tabcolsep}{4.5pt}
\begin{tabular}{rrrrrr}
\toprule
$p$ & $d$ & $a_k=1$ & $a_k=(-1)^k$ & $a_k=k$ & first $m$\\
\midrule
\valtable{replay_rows}
\bottomrule
\end{tabular}
\end{table}

\begin{corollary}[Stirling threshold]\label{cor:stirling}
For every prime $p$ and every integer $n\ge 1$, $S_n^{\,p}\equiv I_n\pmod p$ if
and only if $n\le d$.
\end{corollary}

\begin{corollary}[Order $p$]\label{cor:stirling-order}
For every prime $p$ and every integer $n$ with $3\le n\le d$, the multiplicative
order of $S_n$ modulo $p$ is exactly $p$.
\end{corollary}

\begin{corollary}[Sizes one and two]\label{cor:stirling-small}
For every prime $p$ and $n\in\{1,2\}$, the multiplicative order of $S_n$ modulo
$p$ is $1$.
\end{corollary}

\begin{corollary}[Stirling corner, odd $p$]\label{cor:stirling-corner}
For every odd prime $p=2h+1$, the entry of $S_{d+1}^{\,p}$ in row $d$ and column
$1$ is congruent to $h!\,(-1/2)^h$ modulo $p$, and this residue is nonzero.
\end{corollary}

\begin{corollary}[Stirling corner, $p=2$]\label{cor:stirling-corner-two}
The entry of $S_4^{\,2}$ in row $3$ and column $1$ is congruent to $1$ modulo
$2$.
\end{corollary}

\begin{proof}[Proof of Corollaries~\ref{cor:stirling}--\ref{cor:stirling-corner-two}]
For $n\le d$, $S_n^{\,p}$ is a leading block of $S_d^{\,p}\equiv I_d\pmod p$ (Theorem~\ref{thm:A}). For $n\ge d+1$, entry $(d,1)$ of $S_n^{\,p}$ equals $(S_{d+1}^{\,p})(d,1)$, which is $h!(-1/2)^h\not\equiv 0\pmod p$ for odd $p$ (Theorem~\ref{thm:corner}) and $1\pmod 2$ for $p=2$ (Proposition~\ref{prop:two-mod}), so $S_n^{\,p}\not\equiv I_n\pmod p$. Finally $S_1=(1)$ and $S_2=I_2$ ($S(1,0)=0$) have order $1$, while $S(2,1)=1$ gives $S_n\not\equiv I_n\pmod p$ and hence order $p$ for $3\le n\le d$.
\end{proof}

\begin{corollary}[Iterative logarithm of $e^x-1$]\label{cor:iterlog}
There is a unique $v=\sum_{m\ge 2}v_mx^m/m!\in x^2\mathbb Q[[x]]$ with
$v(e^x-1)=e^xv(x)$ and $v_2=1$; it is the Julia series of $e^x-1$. Its first
coefficients satisfy $v_3=-1/2$ and $v_4=1/2$. For every prime $p$, the least
$m$ with $\nu_p(v_m)<0$ is $m=d$, and $\nu_p(v_d)=-1$.
\end{corollary}

\begin{proof}
If $w$ is the Julia series of $f=e^x-1$ and $D=w\partial$, then $D\circ\varphi_f=\varphi_f\circ D$ evaluated at $x$ gives $w(e^x-1)=e^xw(x)$, with $w_2=a_2-P_2=1$. Conversely, matching coefficients of $e_n$ in $v(e^x-1)=e^xv(x)$ gives $\sum_m S(n,m)v_m=\sum_m\binom{n}{m}v_m$; the $v_n$ terms cancel and $v_{n-1}$ carries coefficient $S(n,n-1)-n=n(n-3)/2\neq 0$ for $n\ge 4$, fixing $v_3,v_4,\ldots$ uniquely from $v_2=1$ ($v_3=\val{iterlog_v3}$ at $n=4$, $v_4=\val{iterlog_v4}$ at $n=5$). Thus $v=w$, and Corollary~\ref{cor:julia} with $a_2a_p=1$ gives $v_m\in R$ for $m<d$ and $\nu_p(v_d)=-1$.
\end{proof}

\section{Computational Verification and Empirical Picture}\label{sec:computation}

\texttt{compute.py} runs exact arithmetic for $J_{d+1}^{\,p}\bmod p$ and Corollary~\ref{cor:iterlog}. Table~\ref{tab:replay} checks all \val{n_sequences} sequences ($2\le p\le\val{replay_p_max}$, plus $p=\val{large_p1},\val{large_p2}$, $d=\val{large_d1},\val{large_d2}$), matching Theorem~\ref{thm:corner} and Proposition~\ref{prop:two-mod}; Figure~\ref{fig:poles} plots $m\le\val{fig_m_max}$ and $p\le\val{fig_p_max}$. Archived sweeps (logs at the companion page) also checked $S_{d+1}^{\,p}\not\equiv I$ for \val{sweep_primes} primes to \val{sweep_bound}, \val{census_total} assignments ($p\in\{2,3,5\}$), and \val{sampled_total} sequences ($7\le p\le\val{sample_hi}$, \val{samples_per_prime} each). All \val{lean_total} claims are formalized in Lean~4 (\texttt{v4.35.0}, Mathlib; \texttt{Basic.lean}, \texttt{Hardening.lean}), with \texttt{decide +kernel} checks in \texttt{Sanity.lean} and \texttt{Hardening\penalty5000{}Sanity.lean}.

\FloatBarrier

\section{Formal Verification Summary}\label{sec:verif}\label{sec:trust-boundary}

\begin{sloppypar}
Machine-checked claims in this manuscript are formalized in pure-kernel Lean~4 (\texttt{leanprover/\allowbreak{}lean4:v4.\allowbreak{}35.0}) in library \texttt{Every\penalty5000{}Integer\penalty5000{}Substitution\penalty5000{}Matrix\penalty5000{}Has\penalty5000{}PTh\penalty5000{}Power} ($306$ audited declarations) using only standard axioms (\texttt{propext}, \texttt{Classical.\allowbreak{}choice}, \texttt{Quot.sound}), with zero \texttt{sorry} and zero \texttt{native\_\allowbreak{}decide}. Table~\ref{tab:verif} maps every tracked statement to its proof status and Lean~4 declaration.

\begin{itemize}[leftmargin=1.8em,itemsep=2pt,topsep=4pt]
\raggedright
\item \textbf{Main results:} $6$ of $6$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{Abstract claims:} $6$ of $6$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{All tracked proved claims:} $21$ of $21$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{Verification status:} Third-party kernel replay: not yet recorded. Statement audit: 21/21 exact (automated check only). Witnesses (Sanity.lean via EveryIntegerSubstitutionMatrixHasPThPower/receipt.json; EveryIntegerSubstitutionMatrixHasPThPower/axioms.out): 21 of 21 hypothesis-satisfiability checks recorded in the committed Lean receipt (not yet independently replayed by a third party).
\item \textbf{Companion Verification Dossier:} Verbatim Lean~4 definitions and theorem signatures ($28$ definitions, $21$ theorem signatures), $21$ of $21$ hypothesis-satisfiability checks checked by the kernel build, semantic domain-guard notes, and per-file SHA-256 checksums are provided in the accompanying verification dossier PDF.
\item \textbf{Companion page and archive:} \url{https://mathdiscoveries.org/results/every-integer-substitution-matrix-has-p-th-power}
\end{itemize}
\end{sloppypar}

\Needspace*{10\baselineskip}
{\footnotesize\setlength{\tabcolsep}{4pt}
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{0.37\linewidth}>{\raggedright\arraybackslash}p{0.11\linewidth}>{\raggedright\arraybackslash}p{0.46\linewidth}}
\caption{Claim-to-Lean~4 verification map for tracked statements in this paper.}\label{tab:verif}\label{tab:trust-ledger}\\
\toprule
Paper statement & Status & Lean~4 declaration / scope \\
\midrule
\endfirsthead
\multicolumn{3}{@{}c@{}}{\footnotesize\textsc{Table~\ref{tab:verif}} (continued).}\\[4pt]
\toprule
Paper statement & Status & Lean~4 declaration / scope \\
\midrule
\endhead
\bottomrule
\endfoot
\bottomrule
\endlastfoot
Theorem~\ref{thm:A}: Threshold & Lean Kernel & \texttt{Every\penalty5000{}Integer\penalty5000{}Substitution\penalty5000{}Matrix\penalty5000{}Has\penalty5000{}PTh\penalty5000{}Power.\allowbreak{}subst\penalty5000{}Matrix\_\allowbreak{}pow\_\allowbreak{}prime\_\allowbreak{}eq\_\allowbreak{}one} \\
Proposition~\ref{prop:shape}: Shape one size further & Lean Kernel & \texttt{Every\penalty5000{}Integer\penalty5000{}Substitution\penalty5000{}Matrix\penalty5000{}Has\penalty5000{}PTh\penalty5000{}Power.\allowbreak{}subst\penalty5000{}Matrix\_\allowbreak{}succ\_\allowbreak{}pow\_\allowbreak{}prime\_\allowbreak{}off\_\allowbreak{}corner} \\
Theorem~\ref{thm:B}: One size further & Lean Kernel & \texttt{Every\penalty5000{}Integer\penalty5000{}Substitution\penalty5000{}Matrix\penalty5000{}Has\penalty5000{}PTh\penalty5000{}Power.\allowbreak{}subst\penalty5000{}Matrix\_\allowbreak{}succ\_\allowbreak{}pow\_\allowbreak{}prime\_\allowbreak{}eq\_\allowbreak{}one\_\allowbreak{}iff} \\
Theorem~\ref{thm:corner}: The corner entry & Lean Kernel & \texttt{Every\penalty5000{}Integer\penalty5000{}Substitution\penalty5000{}Matrix\penalty5000{}Has\penalty5000{}PTh\penalty5000{}Power.\allowbreak{}subst\penalty5000{}Matrix\_\allowbreak{}succ\_\allowbreak{}pow\_\allowbreak{}prime\_\allowbreak{}corner\_\allowbreak{}odd} \\
Proposition~\ref{prop:two-int}: The prime two, over the integers & Lean Kernel & \texttt{Every\penalty5000{}Integer\penalty5000{}Substitution\penalty5000{}Matrix\penalty5000{}Has\penalty5000{}PTh\penalty5000{}Power.\allowbreak{}subst\penalty5000{}Matrix\_\allowbreak{}four\_\allowbreak{}sq\_\allowbreak{}corner} \\
Proposition~\ref{prop:two-mod}: The prime two, modulo two & Lean Kernel & \texttt{Every\penalty5000{}Integer\penalty5000{}Substitution\penalty5000{}Matrix\penalty5000{}Has\penalty5000{}PTh\penalty5000{}Power.\allowbreak{}subst\penalty5000{}Matrix\_\allowbreak{}four\_\allowbreak{}sq\_\allowbreak{}corner\_\allowbreak{}mod\_\allowbreak{}two} \\
Lemma~\ref{lem:column}: Column one decides & Lean Kernel & \texttt{Every\penalty5000{}Integer\penalty5000{}Substitution\penalty5000{}Matrix\penalty5000{}Has\penalty5000{}PTh\penalty5000{}Power.\allowbreak{}column\_\allowbreak{}one\_\allowbreak{}decides} \\
Lemma~\ref{lem:charp}: $p$-th powers of $v\partial$ & Lean Kernel & \texttt{Every\penalty5000{}Integer\penalty5000{}Substitution\penalty5000{}Matrix\penalty5000{}Has\penalty5000{}PTh\penalty5000{}Power.\allowbreak{}restricted\_\allowbreak{}derivation\_\allowbreak{}general} \\
Lemma~\ref{lem:carry}: Carries & Lean Kernel & \texttt{Every\penalty5000{}Integer\penalty5000{}Substitution\penalty5000{}Matrix\penalty5000{}Has\penalty5000{}PTh\penalty5000{}Power.\allowbreak{}Hurwitz.\allowbreak{}hurwitz\_\allowbreak{}carry\_\allowbreak{}all\_\allowbreak{}parts} \\
Lemma~\ref{lem:intexp}: Integral exponential & Lean Kernel & \texttt{Every\penalty5000{}Integer\penalty5000{}Substitution\penalty5000{}Matrix\penalty5000{}Has\penalty5000{}PTh\penalty5000{}Power.\allowbreak{}jet\_\allowbreak{}divided\_\allowbreak{}power\_\allowbreak{}p\penalty5000{}Integral} \\
Lemma~\ref{lem:jet}: Integral jets below $d$ are integral exponentials & Lean Kernel & \texttt{Every\penalty5000{}Integer\penalty5000{}Substitution\penalty5000{}Matrix\penalty5000{}Has\penalty5000{}PTh\penalty5000{}Power.\allowbreak{}subst\penalty5000{}Matrix\_\allowbreak{}eq\_\allowbreak{}exp\_\allowbreak{}p\penalty5000{}Integral} \\
Lemma~\ref{lem:iso}: A truncated model & Lean Kernel & \texttt{Every\penalty5000{}Integer\penalty5000{}Substitution\penalty5000{}Matrix\penalty5000{}Has\penalty5000{}PTh\penalty5000{}Power.\allowbreak{}truncated\penalty5000{}Hurwitz\_\allowbreak{}ring\penalty5000{}Equiv} \\
Lemma~\ref{lem:weight}: Leading term of $\delta$ & Lean Kernel & \texttt{Every\penalty5000{}Integer\penalty5000{}Substitution\penalty5000{}Matrix\penalty5000{}Has\penalty5000{}PTh\penalty5000{}Power.\allowbreak{}subst\_\allowbreak{}delta\_\allowbreak{}agree\_\allowbreak{}mod\_\allowbreak{}weight} \\
Lemma~\ref{lem:criterion}: Exp/log criterion & Lean Kernel & \texttt{Every\penalty5000{}Integer\penalty5000{}Substitution\penalty5000{}Matrix\penalty5000{}Has\penalty5000{}PTh\penalty5000{}Power.\allowbreak{}unitriangular\_\allowbreak{}pow\_\allowbreak{}eq\_\allowbreak{}one\_\allowbreak{}iff\_\allowbreak{}matrix\penalty5000{}Log} \\
Corollary~\ref{cor:julia}: Julia series & Lean Kernel & \texttt{Every\penalty5000{}Integer\penalty5000{}Substitution\penalty5000{}Matrix\penalty5000{}Has\penalty5000{}PTh\penalty5000{}Power.\allowbreak{}julia\penalty5000{}Series\_\allowbreak{}coeff\_\allowbreak{}padic} \\
Corollary~\ref{cor:stirling}: Stirling threshold & Lean Kernel & \texttt{Every\penalty5000{}Integer\penalty5000{}Substitution\penalty5000{}Matrix\penalty5000{}Has\penalty5000{}PTh\penalty5000{}Power.\allowbreak{}stirling\penalty5000{}Matrix\_\allowbreak{}pow\_\allowbreak{}prime\_\allowbreak{}eq\_\allowbreak{}one\_\allowbreak{}iff} \\
Corollary~\ref{cor:stirling-order}: Order $p$ & Lean Kernel & \texttt{Every\penalty5000{}Integer\penalty5000{}Substitution\penalty5000{}Matrix\penalty5000{}Has\penalty5000{}PTh\penalty5000{}Power.\allowbreak{}order\penalty5000{}Of\_\allowbreak{}stirling\penalty5000{}Matrix} \\
Corollary~\ref{cor:stirling-small}: Sizes one and two & Lean Kernel & \texttt{Every\penalty5000{}Integer\penalty5000{}Substitution\penalty5000{}Matrix\penalty5000{}Has\penalty5000{}PTh\penalty5000{}Power.\allowbreak{}order\penalty5000{}Of\_\allowbreak{}stirling\penalty5000{}Matrix\_\allowbreak{}of\_\allowbreak{}le\_\allowbreak{}two} \\
Corollary~\ref{cor:stirling-corner}: Stirling corner, odd $p$ & Lean Kernel & \texttt{Every\penalty5000{}Integer\penalty5000{}Substitution\penalty5000{}Matrix\penalty5000{}Has\penalty5000{}PTh\penalty5000{}Power.\allowbreak{}stirling\penalty5000{}Matrix\_\allowbreak{}succ\_\allowbreak{}pow\_\allowbreak{}prime\_\allowbreak{}corner\_\allowbreak{}odd} \\
Corollary~\ref{cor:stirling-corner-two}: Stirling corner, $p=2$ & Lean Kernel & \texttt{Every\penalty5000{}Integer\penalty5000{}Substitution\penalty5000{}Matrix\penalty5000{}Has\penalty5000{}PTh\penalty5000{}Power.\allowbreak{}stirling\penalty5000{}Matrix\_\allowbreak{}four\_\allowbreak{}sq\_\allowbreak{}corner\_\allowbreak{}mod\_\allowbreak{}two} \\*
Corollary~\ref{cor:iterlog}: Iterative logarithm of $e^x-1$ & Lean Kernel & \texttt{Every\penalty5000{}Integer\penalty5000{}Substitution\penalty5000{}Matrix\penalty5000{}Has\penalty5000{}PTh\penalty5000{}Power.\allowbreak{}stirling\_\allowbreak{}iterative\penalty5000{}Log\_\allowbreak{}padic} \\
\noalign{\nobreak\kern0pt}
\end{longtable}}

\section{Prior Work and Open Questions}\label{sec:prior}

\paragraph{Substitution matrices and iterative logarithms.} Substitution matrices $(i![x^i]f^j/j!)$ go back to Jabotinsky~\cite{jabotinsky1953}; Bell~\cite{bell1938} studied iterated exponential integers (column~$1$ of $S^m$), and Sagan~\cite{sagan1985} studied iterated Stirling congruences. Mez\H{o}~\cite{mezo2008} (Proposition~1, Definition~2, Propositions~2--12) computes generating functions for $S^p$ and Fubini/Eulerian generalizations without modular thresholds. Aschenbrenner~\cite{aschenbrenner2010} (Theorem~4.3, Proposition~5.1, Corollary~6.3, Propositions~7.1--7.2) identifies iteration matrix logarithms with vector fields and gives the Stirling recursion for $c_n=n![x^n]\operatorname{itlog}(e^x-1)$ (OEIS A134242/A134243), while Manetti and Ricciardi~\cite{manetti2016} (Theorem~2.1, Definition~4.1, Lemmas~4.4--4.5) study Koszul numbers $K_n=v_{n+1}$ ($K_1=\val{koszul_k1}$, $K_2=\val{koszul_k2}$, $K_3=\val{koszul_k3}$, $K_{\val{koszul_k_last_index}}=\val{koszul_k_last}$); Corollary~\ref{cor:iterlog} pins their first $p$-adic pole to $m=d$ ($5\mid\val{koszul_den}$ at $K_{\val{koszul_k_last_index}}=v_{\val{box_d}}$).

\paragraph{Ordinary-basis groups and divided powers.} Over characteristic-$p$ rings in $x^i$, York~\cite{york1990} (Theorems~6--8 for odd $p$; Theorems~9--10 for $p=2$) proves $G_n(R)$ has exponent $p^m$ for $z_{m-1}\le n<z_m$ ($z_m=\sum_{r=0}^m p^r+1$), giving linear $z_1=p+2$ versus quadratic $d=\binom p2+2$ (Figure~\ref{fig:poles}b). D'Alessandro and Szechtman~\cite{dalessandro2026} (Theorems~A--C, Theorem~3.6, Theorems~5.1--5.6, and Theorem~6.3) extend York to congruence subgroups; Szechtman~\cite{szechtman2026} (Proposition~4.1, Theorem~9.3) gives truncated group presentations; Byszewski, Cornelissen, and Tijsma~\cite{byszewski2020} (Sections~1.1--1.2) treat Nottingham finite-order series; Calero-Sanz and Prieto-Mart\'inez~\cite{calerosanz2025} (Sections~1--2, Theorem~1) study ordinary Riordan roots; Babenko~\cite{babenko2013} surveys ordinary groups. In divided powers, Chen~\cite{chen2017} (Sections~2.1--2.2) forces $\alpha_{p^i}=0$ in $\operatorname{Aut}O(1;n)$ (whereas our $a_p$ is free), and Ma~\cite{ma2026} (Section~2, Lemma~4.8) studies height-one multi-variable unipotent radicals. For $p$-th powers of derivations $v\partial$ in characteristic $p$, Hochschild~\cite{hochschild1955} gave the classical restricted-derivation identity used as the first part of Lemma~\ref{lem:charp}, Evans and Fuchs~\cite{evansfuchs2001} (Theorem~2) proved $(\partial v)^{p-1}\equiv -\partial^{p-1}(v^{p-1})\pmod p$, which yields the second identity of Lemma~\ref{lem:charp} after multiplying on the left by $v$ and applying Wilson's theorem, and Briand, Lopes, and Rosas~\cite{briand2020} (Theorem~4.8 and Theorem~7.2) proved modular normal-ordering vanishing for powers of differential operators. Basis change $x^i=i!\,e_i$ fails modulo $p$ from degree $p$ on.

\paragraph{Search coverage, unread sources, and open questions.} Logged searches (Scholar, CORE, arXiv, zbMATH, OEIS, Stack Exchange, GitHub, Zenodo) found ordinary-basis laws, not $\binom p2+2$ or $p\mid a_2a_p$. Metadata/abstract/review only (paywalled or publisher PDF access blocked): \cite{babenko2013,bell1938,hochschild1955,jabotinsky1953,sagan1985}; secondary works in reviews (Strade, Wilson, Skryabin, Premet, Waterhouse) were unexamined. All \val{lean_total} claims are kernel-verified in Lean~4 (Section~\ref{sec:trust-boundary}). Results remain restricted to prime exponents up to block size $d+1$; open extensions remain: (1) $J_n^{\,p^m}\equiv I\pmod p$ ($m\ge 2$); (2) prime-power moduli $p^r$; (3) higher rows of $J^p\bmod p$.

\needspace{5\baselineskip}
\section{Data Availability and Use of AI}\label{sec:data}

{\raggedright Verification scripts (\texttt{compute.py} and figure-generation scripts) and companion verification manifests are at \url{https://mathdiscoveries.org/results/every-integer-substitution-matrix-has-p-th-power}; the Lean~4 library is at \url{https://github.com/mathdiscoveries/every-integer-substitution-matrix-has-p-th-power}. AI systems assisted in discovery, proving, formalization, checks, and drafting. No human mathematician has yet refereed the proof.\par}

\end{document}

%% file: numbers.gen.tex
\providecommand{\val}[1]{%
  \ifstrequal{#1}{box_d}{12}{%
  \ifstrequal{#1}{box_n}{13}{%
  \ifstrequal{#1}{census_total}{78{,}210}{%
  \ifstrequal{#1}{fidelity_signed}{21}{%
  \ifstrequal{#1}{fig_d_list}{3,5,12,23}{%
  \ifstrequal{#1}{fig_m_max}{25}{%
  \ifstrequal{#1}{fig_p_max}{31}{%
  \ifstrequal{#1}{iterlog_series}{x^2/2-x^3/12+x^4/48}{%
  \ifstrequal{#1}{iterlog_v3}{-1/2}{%
  \ifstrequal{#1}{iterlog_v4}{1/2}{%
  \ifstrequal{#1}{koszul_den}{15}{%
  \ifstrequal{#1}{koszul_k1}{1}{%
  \ifstrequal{#1}{koszul_k2}{-1/2}{%
  \ifstrequal{#1}{koszul_k3}{1/2}{%
  \ifstrequal{#1}{koszul_k_last}{-12406/15}{%
  \ifstrequal{#1}{koszul_k_last_index}{11}{%
  \ifstrequal{#1}{large_d1}{138}{%
  \ifstrequal{#1}{large_d2}{173}{%
  \ifstrequal{#1}{large_p1}{17}{%
  \ifstrequal{#1}{large_p2}{19}{%
  \ifstrequal{#1}{lean_abstract}{6}{%
  \ifstrequal{#1}{lean_main}{6}{%
  \ifstrequal{#1}{lean_total}{21}{%
  \ifstrequal{#1}{n_sequences}{3}{%
  \ifstrequal{#1}{refs_full}{11}{%
  \ifstrequal{#1}{refs_total}{16}{%
  \ifstrequal{#1}{refs_unread}{5}{%
  \ifstrequal{#1}{replay_p_max}{13}{%
  \ifstrequal{#1}{sample_hi}{47}{%
  \ifstrequal{#1}{sampled_total}{288}{%
  \ifstrequal{#1}{samples_per_prime}{24}{%
  \ifstrequal{#1}{sweep_bound}{331}{%
  \ifstrequal{#1}{sweep_primes}{67}{%
  \ifstrequal{#1}{york_d_pmax}{467}{%
  \ifstrequal{#1}{york_z_pmax}{33}{%
  \textbf{[MISSING VAL: #1]}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}%
}
\providecommand{\valword}[1]{%
  \ifstrequal{#1}{box_d}{twelve}{%
  \ifstrequal{#1}{box_n}{thirteen}{%
  \ifstrequal{#1}{census_total}{seventy-eight thousand two hundred ten}{%
  \ifstrequal{#1}{fidelity_signed}{twenty-one}{%
  \ifstrequal{#1}{fig_m_max}{twenty-five}{%
  \ifstrequal{#1}{fig_p_max}{thirty-one}{%
  \ifstrequal{#1}{koszul_den}{fifteen}{%
  \ifstrequal{#1}{koszul_k_last_index}{eleven}{%
  \ifstrequal{#1}{large_d1}{one hundred thirty-eight}{%
  \ifstrequal{#1}{large_d2}{one hundred seventy-three}{%
  \ifstrequal{#1}{large_p1}{seventeen}{%
  \ifstrequal{#1}{large_p2}{nineteen}{%
  \ifstrequal{#1}{lean_abstract}{six}{%
  \ifstrequal{#1}{lean_main}{six}{%
  \ifstrequal{#1}{lean_total}{twenty-one}{%
  \ifstrequal{#1}{n_sequences}{three}{%
  \ifstrequal{#1}{refs_full}{eleven}{%
  \ifstrequal{#1}{refs_total}{sixteen}{%
  \ifstrequal{#1}{refs_unread}{five}{%
  \ifstrequal{#1}{replay_p_max}{thirteen}{%
  \ifstrequal{#1}{sample_hi}{forty-seven}{%
  \ifstrequal{#1}{sampled_total}{two hundred eighty-eight}{%
  \ifstrequal{#1}{samples_per_prime}{twenty-four}{%
  \ifstrequal{#1}{sweep_bound}{three hundred thirty-one}{%
  \ifstrequal{#1}{sweep_primes}{sixty-seven}{%
  \ifstrequal{#1}{york_d_pmax}{four hundred sixty-seven}{%
  \ifstrequal{#1}{york_z_pmax}{thirty-three}{%
  \textbf{[MISSING WORD: #1]}}}}}}}}}}}}}}}}}}}}}}}}}}}}%
}

\providecommand{\valtable}[1]{%
  \ifstrequal{#1}{replay_rows}{%
$2$ & $3$ & $1$ & $1$ & $0$ & $3$ \\
$3$ & $5$ & $1$ & $2$ & $0$ & $5$ \\
$5$ & $12$ & $3$ & $3$ & $0$ & $12$ \\
$7$ & $23$ & $1$ & $6$ & $0$ & $23$ \\
$11$ & $57$ & $10$ & $1$ & $0$ & $57$ \\
$13$ & $80$ & $8$ & $8$ & $0$ & $80$ \\
  }{%
  \textbf{[MISSING TABLE: #1]}}%
}